\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Unimodular traffic budgets for exact repair},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 94A15, 94B60, 90C10},
  pdfkeywords={exact repair, distributed storage, total unimodularity, parity layers}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{four_bad}{791}{%
  \ifstrequal{#1}{four_tu}{233}{%
  \ifstrequal{#1}{three_bad}{1}{%
  \ifstrequal{#1}{three_tu}{7}{%
  \textbf{[MISSING VAL: #1]}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{four_bad}{seven hundred ninety-one}{%
  \ifstrequal{#1}{four_tu}{two hundred thirty-three}{%
  \ifstrequal{#1}{three_bad}{one}{%
  \ifstrequal{#1}{three_tu}{seven}{%
  \textbf{[MISSING WORD: #1]}}}}}%
}

\title[Unimodular traffic budgets for exact repair]{Unimodular traffic budgets for exact repair}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 23, 2026}
\subjclass[2020]{94A15, 94B60, 90C10}
\keywords{exact repair, distributed storage, total unimodularity, parity layers}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $1$ of $1$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/unimodular-traffic-budgets-for-exact-repair}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
In a system of $n\ge 2$ storage nodes, any $n-1$ nodes recover the file and the survivors repair a failed node exactly. Each node has its own storage cap. A family of possibly overlapping groups containing the full node set limits the traffic within each group, summed over one repair of each node and divided by two. We give a linear feasibility test for nonnegative real budgets and file rates. It characterizes achievability by deterministic codes, allowing limits and nonlinear maps, for every integer alphabet size $q\ge 2$ and all such data exactly when the group incidence matrix is totally unimodular. In this case single-parity layers realize integral witnesses at block length one and rational feasible data after scaling. Otherwise one rational instance passes the test but has positive target rate unattainable over every alphabet. The converse applies Tian's ordered repair inequality on subsets and uses equality across groups to rule out all codes for that instance. Companion page and archive: \url{https://mathdiscoveries.org/results/unimodular-traffic-budgets-for-exact-repair}.
\end{abstract}

\maketitle

\section{Repair under simultaneous budgets}

If two of three pairs must stay silent during repair, the remaining pair can protect a file by replication. Silence that last pair and every repaired word must be constant. A linear test on each group can nevertheless allow a positive rate. We determine exactly which families of groups prevent this discrepancy.

\subsection{Model}
Fix integers $n,q\ge 2$. A file ranges over a finite nonempty set $\mathcal M$. Node $i$ of the set $V$ of $n$ nodes stores a word $W_i$ of length $\ell_i$ over an alphabet of size $q$. Any $n-1$ words recover the file. To repair node $j$, each other node $i$ sends a word $S_{ij}$ of length $\beta_{ij}$ determined by $W_i$ alone. Together these messages recover $W_j$ exactly. Lengths are fixed nonnegative integers. The maps from files to words and all repair maps are deterministic and may be nonlinear.

A family $\mathcal L$ of subsets of $V$ contains $V$. For $T\in\mathcal L$ charge
\[
 t(T)=\tfrac12\sum_{i,j\in T,\ i\ne j}\beta_{ij}.
\]
This counts half the internal traffic over one repair of each node. The factor gives one unit for a pair exchanging one symbol each way. The budget imposes no separate cap per message or per failure.

The storage caps $\alpha_i$, traffic caps $B_T$ and file rate $F$ are nonnegative reals. Call these data $q$-achievable if for every $\varepsilon>0$ some positive integer $N$ and some code satisfy
\[
\begin{aligned}
 \log_q|\mathcal M|&\ge N(F-\varepsilon),\\
 \ell_i&\le N(\alpha_i+\varepsilon) &&(i\in V),\\
 t(T)&\le N(B_T+\varepsilon) &&(T\in\mathcal L).
\end{aligned}
\]
Write $a(T)=\sum_{i\in T}a_i$ and $c_r=r(r+1)/2$.
Our test asks for real $a_i,R$ satisfying
\begin{equation}\label{eq:test}
\begin{aligned}
 0\le a_i&\le\min(\alpha_i,R), & F&=a(V)-R,\\
 B_T&\ge r a(T)-c_rR && 
\end{aligned}
\end{equation}
for every node and every group $T\in\mathcal L$ with integer $1\le r\le |T|$. All rows share the same witnesses. Call a matrix totally unimodular (TU) if every square minor belongs to $\{-1,0,1\}$.

\begin{theorem}\label{thm:main}
For $n\ge 2$ and $V\in\mathcal L$, the incidence matrix with rows $T\in\mathcal L$ and columns $i\in V$ is TU if and only if, for every integer $q\ge 2$ and all nonnegative real data, $q$-achievability is equivalent to feasibility of~\eqref{eq:test}.

If the matrix is TU, for every such $q$ integral $a_i,R,F$ satisfying~\eqref{eq:test} give $R$ independent single-parity layers at block length one with file size $F$, storage exactly $a_i$ and traffic at most $B_T$. For rational feasible $\alpha_i,B_T,F$, layers at some positive integer block length $N$ give file size $NF$, storage at most $N\alpha_i$ and traffic at most $NB_T$.

If the matrix fails TU, some rational nonnegative data with $F>0$ pass~\eqref{eq:test} but are not $q$-achievable for any $q\ge 2$.
\end{theorem}

The distinction is between a criterion for all data and the feasibility of a particular budget. Even for a family failing TU the test is always necessary. We do not characterize its entire achievable region.

\subsection{One more silent pair}
Return to the opening example. Take $\alpha_i=1/2$ for all three nodes, $B_V=1/2$ and $F=1/2$. Give pairs $\{1,2\}$ and $\{2,3\}$ zero budget. At block length two the file is a single symbol. Storing it at nodes one and three, leaving node two empty, and sending it only between the two copies attains the data. There are two directed symbols per repair cycle, so the unscaled charge is one.

Add the pair $\{1,3\}$ with zero budget. The test still accepts $a=\alpha$, $R=1$. Each pair has sum one and the full sum is $3/2$. Yet all three pair charges together are the full charge. With slack $\varepsilon$ their sum is at most $3N\varepsilon$. The list of all repair messages determines all stored words, hence the file. Consequently $N(F-\varepsilon)\le6N\varepsilon$, impossible for arbitrarily small slack. The three pair rows have determinant of absolute value two. This is the smallest instance of the obstruction below.

\subsection{Relation to earlier results}

For equal storage caps and $\mathcal L=\{V\}$ the answer follows from Tian~\cite{tian}, Theorem~1. Concatenate independent copies over all node permutations. After rescaling, storage and directed lengths are their respective averages. Thus a total cap $B_V$ gives the common message cap $\beta=B_V/\binom n2$, which in turn implies the total cap. With common caps $\alpha,\beta$, Tian gives $F\le(n-1)\alpha$ and
\[
 c_rF\le n c_{r-1}\alpha+\binom n2\beta
 \qquad (1\le r\le n-1).
\]
These follow from~\eqref{eq:test} by substituting $R=a(V)-F$ and using $a(V)\le n\alpha$. Conversely take $a_i=\alpha$ and $R=n\alpha-F$. The last row at $r=n$ is redundant since $a(V)\le nR$. This reduction loses the individual rows when the budgets are asymmetric. Tian's earlier results cover four through seven nodes~\cite{short,four,five,six}. Earlier bounds include those for linear codes with $n\ge4$~\cite{linear} and the exact-repair bounds of~\cite{gap,outer}.

Parity groups appear in the canonical construction of Tian et al.~\cite{layers}. Elyasi and Mohajer~\cite{cascade}, Theorem~1, give cascade modes for recovery threshold $k$ and helper count $k\le d<n$ over suitable finite fields. Mohajer~\cite{recent}, Theorem~1, gives the common-parameter region for $k=4$ and $n>d\ge4$. Here $k=d=n-1$ throughout. Heterogeneous functional repair with average resources~\cite{het}, prescribed cluster links~\cite{cluster} and rack helpers~\cite{rack} use different constraints. Irredundancy in entropy coordinates~\cite{jing} does not give a code realizing the projected budgets.

Our argument has three steps. First, we use Tian's conditional copies to retain a single set of pair weights across all subsets. Second, integer decomposition chooses parity groups simultaneously. Third, we turn a bad minor into an obstruction to every code, since the failure of a rounding algorithm alone would exclude no other construction.

\section{A common bound on every subset}

Put $\phi(u)=\max_{r\in\mathbb Z_{\ge0}}(ru-c_r)$ for $u\ge0$. Successive affine terms differ by $u-r$ when passing from $r-1$ to $r$. Thus $r=\lfloor u\rfloor$ attains the maximum. The graph joins successive values $\phi(m)=m(m-1)/2$ linearly. For $R>0$, $a_i\in[0,R]$ and $B_T\ge0$, the traffic rows of~\eqref{eq:test} say precisely
\[
 B_T\ge R\phi(a(T)/R),
\]
since the maximizing index is at most $|T|$.

\subsection{Ordered repair}
We give Tian's argument~\cite{tian}, Section~4, to make clear why it works after conditioning. Use base $q$ entropies. Consider any ordered finite set of nodes with an arbitrary finite joint law of their words $W$, the same local dependence of messages and exact repair on the support. Put
\[
 A=\sum_i H(W_i),\quad E=H(W),\quad
 U=\sum_{i<j} H(S_{ij}).
\]
A subscript denotes conditioning each entropy on the indicated variable. For every positive integer $r$,
\begin{equation}\label{eq:order}
 U+c_{r-1}A\ge c_r E.
\end{equation}
Indeed, let $W_{>i}$ denote the later words. They supply all messages from later helpers into $i$. For receiver $j$, expand $H(W_j\mid W_{>j})$ as mutual information with the incoming messages from earlier helpers, taken in descending order. In the summand for $i<j$ the first message entropy is at most $H(S_{ij})$. The subtracted entropy conditions on $W_j$, $W_{>j}$ and the messages from indices strictly between $i$ and $j$, all functions of $W_{>i}$. It is at least $H(S_{ij}\mid W_{>i})$. Summing gives
\[
 E+\sum_{i<j} H(S_{ij}\mid W_{>i})\le U.
\]
This proves the base case. Given $W$, draw the $Y_i$ independently from the respective laws of $W_{>i}$ given $W_i$. For $Y=(Y_i)_i$ the pair $(W_i,Y_i)$ has the law of $(W_i,W_{>i})$. Consequently $A_Y\le E$ by the reverse chain rule, and $U_Y\le U-E$ by the last display. Conditional independence gives
\[
 I(W;Y)\le\sum_i I(W_i;Y_i)=A-E.
\]
Thus $E_Y\ge 2E-A$. Indeed $H(Y)\le\sum_i H(Y_i)$ while $H(Y\mid W)=\sum_i H(Y_i\mid W_i)$. Each positive conditioning event $Y=y$ preserves repair. Apply~\eqref{eq:order} at index $r$ under each such law and average to obtain
\[
 U-E+c_{r-1}E\ge c_r(2E-A).
\]
Rearranging proves the next index.

\subsection{Keeping the pair entropies}

\begin{theorem}\label{thm:necessary}
For $n,q\ge2$, $V\in\mathcal L$ and nonnegative real data, $q$-achievability implies~\eqref{eq:test}.
\end{theorem}
Choose a uniform file. For a code at scale $N$, write
\[
 a_i=H(W_i)/N,\quad F_0=H(W)/N,\quad R=a(V)-F_0.
\]
The joint words and file determine each other. Reconstruction gives $a_i\le R$. Define
\[
 b_{ij}=\frac{H(S_{ij})+H(S_{ji})}{2N}
\]
for distinct nodes, and let $b(T)$ sum these nonnegative weights over unordered pairs in $T$. Fix the words outside any nonempty $T$ at a value of positive probability. Outside messages are then constants, so the nodes in $T$ form a repair system. Apply~\eqref{eq:order} in both orders, one the reverse of the other. Average the results and then average over the outside words. Removing conditioning on the left only increases it. On the right,
\[
 H(W_T\mid W_{V\setminus T})\ge N(a(T)-R).
\]
It follows that
\begin{equation}\label{eq:pairs}
 b(T)\ge r a(T)-c_rR\qquad(r\ge1).
\end{equation}
This also holds for the empty set. We will use it on groups with no budget.

For achievable data take codes with slack tending to zero. Entropies are bounded by lengths. The storage caps bound $a$, the full budget bounds each $b_{ij}$ and $0\le F_0\le a(V)$. Along a common convergent subsequence let the limiting rate be $F_*\ge F$. The limits satisfy $a_i\le\alpha_i$ and $b(T)\le B_T$ on budgeted groups. Replacing $a(V)-F_*$ by the larger $R=a(V)-F$ preserves $a_i\le R$ and~\eqref{eq:pairs}. This proves necessity with one common array $b$.

\section{Building layers by simultaneous rounding}

\begin{theorem}\label{thm:measures}
For any finite list of nonempty supports on $n$ nodes and $q\ge2$, a layer superposition exists. Every such code has file size $\sum_S(|S|-1)$, storage at $i$ equal to the number of supports containing $i$, and traffic $\sum_S\binom{|S\cap T|}{2}$ in every $T$, with multiplicities.
\end{theorem}
On a nonempty support $S$ choose one parity node. The other nodes of $S$ store independent symbols modulo $q$. The parity node stores their sum. The remaining nodes store nothing. To repair a member all other members send their symbols. Subtraction recovers a missing data symbol for composite $q$ as well. A singleton stores a constant. Independent layers concatenate, allowing repetitions and the empty list. A layer contributes its indicator to storage, $|S|-1$ to file size and $\phi(|S\cap T|)$ to traffic in every $T$.

Suppose the matrix is TU. If $R=0$ the empty list suffices. Otherwise set $x=a/R$, so $x(V)=1+F/R\ge1$. Let $P$ be the unit cube cut by
\[
 \lfloor x(T)\rfloor\le z(T)\le\lceil x(T)\rceil
 \qquad(T\in\mathcal L).
\]
Every vertex is integral, the Hoffman--Kruskal argument~\cite{hk}. Indeed independent tight rows at a vertex give a square system. Expanding along coordinate rows leaves a minor of the incidence matrix up to sign, or a unit determinant. Nonsingularity forces absolute determinant one, so the integer right sides give integer coordinates. This also works for any integral lower and upper bounds on the same rows. The full row excludes the empty support.

Express $x\in P$ as a convex combination of vertices with weights $\lambda_j$. For each group the two rounding endpoints lie on one linear piece of $\phi$. Hence assigning weight $R\lambda_j$ to each vertex layer gives exactly $a,F$ and traffic $R\phi(x(T))$. Taking $\lfloor NR\lambda_j\rfloor$ copies respects all upper bounds and loses at most the sum of the file sizes of the finitely many vertex layers. Dividing by $N$ proves achievability.

\begin{theorem}\label{thm:integral}
For $n,q\ge2$, $V\in\mathcal L$ and TU incidence, let $a_i,R,F$ be nonnegative integers with $a_i\le R$ and $F+R=a(V)$. Given nonnegative real group caps satisfying the traffic rows of~\eqref{eq:test}, $R$ parity layers attain file size $F$, storage exactly $a_i$ and traffic at most $B_T$ on each group.
\end{theorem}
For integral witnesses use the integer decomposition of Baum and Trotter~\cite{bt}. Here is a direct proof. Starting with $a\in RP$, suppose the integral remainder $u$ belongs to $\rho P$ for a positive integer $\rho$. Choose a vertex of
\[
 P\cap\bigl(u-(\rho-1)P\bigr).
\]
This intersection contains $u/\rho$ and uses the same row directions with integral bounds, so the vertex is integral. Subtract it and continue until the remainder lies in $0P=\{0\}$. The resulting $R$ layers have the claimed exact sizes and traffic by the same linearity. 

\begin{theorem}\label{thm:rational}
For $n,q\ge2$, $V\in\mathcal L$ and TU incidence, nonnegative rational data satisfying~\eqref{eq:test} admit layers at a positive integer scale $N$ with file size $NF$, storage at most $N\alpha_i$ and traffic at most $NB_T$ for each budgeted group.
\end{theorem}
For rational budgets and rate, a feasible rational linear system with weak inequalities has a rational point, for example by elimination and rational back substitution. Clear denominators of the witnesses and rate and apply the integral result. Decomposition results for integer hulls, such as~\cite{gij}, require membership in the scaled hull. Feasibility of the original inequalities alone need not give this.

\section{A bad minor excludes arbitrary codes}

\begin{theorem}\label{thm:bad}
For $n\ge2$ and $V\in\mathcal L$ with non-TU incidence, some rational nonnegative caps and rational $F>0$ satisfy~\eqref{eq:test} and fail $q$-achievability simultaneously for all integers $q\ge2$.
\end{theorem}
Select a square submatrix $M$ with $|\det M|\ge2$, column set $C$ and selected group rows. Some column $y$ of $M^{-1}$ is nonintegral by the determinant formula. On $C$ put $x_i=y_i-\lfloor y_i\rfloor$ and elsewhere put $x_i=0$. This nonzero rational vector has entries in $[0,1)$ and integral sum on each selected row, since $Mx_C$ is integral.

Write $s=x(V)$. If $s<1$ all selected sums vanish, contradicting invertibility. If $s=1$ each selected row contains all or none of the positive support. That support has at least two indices, giving equal columns. Hence $s>1$. Set
\[
 \alpha=x,\qquad B_T=\phi(x(T)),\qquad F=s-1 .
\]
These rational data pass the test with $a=x$, $R=1$. Suppose they are achievable and take the limiting $a,R,b$ above.

\subsection{Forcing the witness}
We have $a\le x$, $a(V)=s-1+R$ and total deficit $1-R\ge0$. If $r=\lfloor s\rfloor\ge2$, the full row gives
\[
 rs-c_r\ge b(V)\ge r(s-1+R)-c_rR.
\]
Thus $(c_r-r)(1-R)\le0$ and $R=1$. If $1<s<2$, each selected sum is zero or one. In the first case $a(T)=0$. In the second case $b(T)=0$, so~\eqref{eq:pairs} gives $a(T)\le R$ while the total deficit gives $a(T)\ge R$. Hence $Ma_C=RMx_C$, and $a$ and $x$ vanish off $C$. This yields $a=Rx$ and $Rs=s-1+R$, again forcing $R=1$. In both cases $a=x$. We now have
\[
 b(U)\ge\phi(x(U))\quad(U\subseteq V)
\]
with equality on every budgeted group.

\subsection{Using the neighboring subsets}
Fix a selected $T$ and put $m=x(T)$. For $i\in T$ with $m\ge1$, delete $i$. The slope on $[m-1,m]$ gives
\[
 \sum_{j\in T\setminus\{i\}}b_{ij}
 \le\phi(m)-\phi(m-x_i)=(m-1)x_i.
\]
Summing gives equality since both totals are $m(m-1)$. Each bound is therefore tight. For $m=0$ both sides vanish directly.

For $i\notin T$ add $i$ instead. The next slope gives $\sum_{j\in T}b_{ij}\ge m x_i$. Partitioning the pairs of $V$ yields
\[
 \phi(s)\ge\phi(m)+\phi(s-m)+m(s-m)=\phi(s).
\]
The last identity follows by translating the linear pieces by the integer $m$. All the lower bounds on the crossing sums must therefore be equalities. Finally $x_j=0$ implies $b(V\setminus\{j\})\ge\phi(s)=b(V)$, so every weight incident to $j$ vanishes.

Set $D_{ii}=x_i-x_i^2$ and $D_{ij}=b_{ij}-x_ix_j$ for $i\ne j$. The two tight sums give
\[
 \sum_{j\in T}D_{ij}=0
\]
for every $i$ and every selected $T$. Columns outside $C$ vanish. Thus $M$ annihilates each row of $D$ restricted to $C$ and viewed as a column vector. Invertibility makes $D$ zero, contradicting its positive diagonal at any positive coordinate of $x$. This proves Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:iff}
For $n\ge2$ and $V\in\mathcal L$, incidence is TU exactly when, for all integers $q\ge2$ and nonnegative real data, $q$-achievability and~\eqref{eq:test} are equivalent.
\end{theorem}
Necessity and rounding give the forward direction. The rational obstruction disproves universal exactness whenever TU fails.

\section{Small families and scope}
Take the full set and any collection of distinct proper subsets of size at least two. On three labeled nodes there are $\val{three_tu}$ TU families and $\val{three_bad}$ failures. On four nodes the corresponding counts are $\val{four_tu}$ and $\val{four_bad}$. The accompanying enumeration computes each square minor of order at least two by expansion, stopping at the first violation for a given row set. It marks every family containing those rows. Empty and singleton rows cannot cause a first violation by expansion. The counts illustrate the criterion and play no role in its proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Unimodular\allowbreak{}Traffic\allowbreak{}Budgets\allowbreak{}For\allowbreak{}Exact\allowbreak{}Repair} ($74$ public declarations axiom-checked in the sealed snapshot; $91$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 7/7 exact (automated check only). Witness module (Sanity.lean via UnimodularTrafficBudgetsForExactRepair/receipt.json): 7 of 7 binder-inhabitation checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($9$ definitions, $7$ theorem signatures), $7$ of $7$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/unimodular-traffic-budgets-for-exact-repair}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}25-\allowbreak{}000148}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Group budget criterion & Lean Kernel & \texttt{Unimodular\allowbreak{}Traffic\allowbreak{}Budgets\allowbreak{}For\allowbreak{}Exact\allowbreak{}Repair.\allowbreak{}group\_\allowbreak{}budget\_\allowbreak{}iff\_\allowbreak{}totally\allowbreak{}Unimodular} \\
Theorem~\ref{thm:necessary}: Necessity for every family & Lean Kernel & \texttt{Unimodular\allowbreak{}Traffic\allowbreak{}Budgets\allowbreak{}For\allowbreak{}Exact\allowbreak{}Repair.\allowbreak{}conditions\_\allowbreak{}of\_\allowbreak{}achievable} \\
Theorem~\ref{thm:measures}: Parity layer identities & Lean Kernel & \texttt{Unimodular\allowbreak{}Traffic\allowbreak{}Budgets\allowbreak{}For\allowbreak{}Exact\allowbreak{}Repair.\allowbreak{}layer\allowbreak{}Superposition\_\allowbreak{}exists\_\allowbreak{}and\_\allowbreak{}measures} \\
Theorem~\ref{thm:integral}: Integral witnesses & Lean Kernel & \texttt{Unimodular\allowbreak{}Traffic\allowbreak{}Budgets\allowbreak{}For\allowbreak{}Exact\allowbreak{}Repair.\allowbreak{}integral\_\allowbreak{}data\_\allowbreak{}layers} \\
Theorem~\ref{thm:rational}: Rational budgets & Lean Kernel & \texttt{Unimodular\allowbreak{}Traffic\allowbreak{}Budgets\allowbreak{}For\allowbreak{}Exact\allowbreak{}Repair.\allowbreak{}rational\_\allowbreak{}data\_\allowbreak{}layers} \\
Theorem~\ref{thm:bad}: A rational obstruction & Lean Kernel & \texttt{Unimodular\allowbreak{}Traffic\allowbreak{}Budgets\allowbreak{}For\allowbreak{}Exact\allowbreak{}Repair.\allowbreak{}exists\_\allowbreak{}rational\_\allowbreak{}not\_\allowbreak{}achievable} \\
Theorem~\ref{thm:iff}: Universal exactness & Lean Kernel & \texttt{Unimodular\allowbreak{}Traffic\allowbreak{}Budgets\allowbreak{}For\allowbreak{}Exact\allowbreak{}Repair.\allowbreak{}totally\allowbreak{}Unimodular\_\allowbreak{}iff\_\allowbreak{}achievable\_\allowbreak{}iff\_\allowbreak{}conditions} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Verification Notes, Data and Use of AI}
Lean~4 proves all seven of seven compared statements without external hypotheses. The combined theorem is Theorem~\ref{thm:main}. Its equivalence, two attainment statements, rational obstruction, necessary conditions and layer identities are the six supporting statements. The intermediate entropy argument is part of the proof. The small enumeration in \texttt{compute.py} and the illustrative examples are outside the comparison. AI systems developed and checked the proof, formalization, computation and manuscript. No human mathematician has yet refereed the proof.

\end{document}